\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,tikz}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\game}{Pac-Man}
\newcommand{\repo}[2]{\href{https://github.com/long-algorithms/pacman-patterns/blob/2a1e0f70e0608b734565f6a548da4d4c241196b7/#1}{#2}}
\newcommand{\titletext}{Enumerating fast two-key routes on the ninth key of Pac-Man}
\hypersetup{pdftitle={\titletext},pdfauthor={Christopher D. Long},pdfsubject={Data Structures and Algorithms (cs.DS)},pdfkeywords={route enumeration, frontier dynamic programming, time windows, Pac-Man, transducers}}
\title{\titletext}
\author{Christopher D. Long}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
How many ways can one clear a deterministic arcade maze in a given time?
We study board 21 of \game{} from a fixed entry state, requiring all 244 dots,
both time-limited keys and no death. We combine a geometric search over
tile crossings with a frame-by-frame search over joystick inputs.
A backward calculation on the recorded transition graph distinguishes
input sequences, crossing words and edge multisets. At 2,227 frames
(36.7455 seconds), the accepted input sequences produce just 13 crossing words in six families,
although the number of sequences has 1,266 decimal digits. Seven words admit schedules with
101 joystick changes, the least in this graph. We give an output-sensitive
bound for recovering words and their minimum-change schedules.
Under explicit assumptions on motion, prize timing, search coverage and
machine simulation, the exclusion through 2,226 frames makes this time
optimal. We state which finite calculations have been checked in Lean
and which steps still depend on executable models.
\end{abstract}

\section{One board, three counting problems}
\label{sec:intro}
At an upper junction a player can go one tile to the left and back, go
down and back, then go two tiles to the right and back. Reversing the
order of the two horizontal excursions changes the route. In our two
\emph{Fever Dream} replays the sampled player positions differ for only
35 frames. The ghosts follow the same sampled paths throughout, the
player collects the same two prizes at the same times, and both plays
finish on the same dot. Even the directed edge multiplicities agree.
A list of edges with traversal counts loses this distinction.

The opposite problem arises if one counts joystick inputs. A player
can often release the stick while moving, or request a turn several
frames before reaching the junction. Many input sequences describe one
route. We want to distinguish the order of crossings while retaining
the ability to ask questions about the controls. For example, does a
particular detour require extra joystick changes even if it is just as fast?

We study the original arcade game at its ninth key, board 21. Players
have developed precisely timed patterns for this board
\cite{dossier,patterns}. Its two prizes appear at the same location.
Their availability depends on how many dots the player has already
eaten. A detour can therefore change both the future position of a ghost
and the deadline for collecting a key. Even the distance objective is
subtle. Some of our 334-crossing routes tie 331-crossing routes, and
both beat another 331-crossing route by two frames.

\paragraph{Contributions.}
We describe a search that first discards expensive crossing orders,
then tests surviving possibilities against the arcade program.
A projection onto the first leg of a walk allows many completions to
share a test of the first prize window. The temporal search merges states
while retaining sufficient information to enumerate the different routes
that still win. We prove a bound on the work required to compute the output
words and the least number of control changes for each of them. Finally,
we supply a small graph on which the counting and control problems can
be reproduced without the game program \cite{archive}.

There are two distinct levels of evidence. An exact finite calculation
on the supplied graph gives the counts and minima in Section~\ref{sec:results}.
Its interpretation as the complete set of fastest plays depends on the
hypotheses of Theorem~\ref{thm:transfer}. A reader can check the finite
calculation while withholding judgment on that interpretation.

\paragraph{Related work.}
In January 2012, up2ng asked how quickly one could
collect every dot and both keys on the ninth key if ghost collisions
were disabled \cite[reply 14]{forum}. Todd (qnz) described first
sketching Unpattern without ghosts and then adapting the route and
timing to survive \cite[reply 24]{forum}. Thus both the relaxed
question and the idea of separating geometry from survival predate
this work. Scroggs \cite{scroggs} applied odd-vertex pairing to covering
the dotted corridors, explicitly setting ghosts aside. A tool-assisted
run of boards 1--21 \cite{tas} reports using Unpattern for the ninth
key. Here we ask for all orders at one deadline from a
specified state, with two timed prizes and unrestricted reversals.
Pittman's account \cite{dossier} describes cornering, dot-dependent prizes
and the simultaneous exchange of tiles with a ghost. Pepels, Winands and
Lanctot \cite{pepels} study real-time control in \emph{Ms Pac-Man} using
Monte Carlo tree search. Our problem fixes the initial state and optimizes
a finite open-loop action sequence. JaffarPlus \cite{jaffar}
also searches emulator states breadth first, using rewards to prioritize
them. The exclusion here needs a lower bound for every cost-based
rejection. Lysenko's RatNES project \cite{ratnes}
motivated our separation of emulator execution, observations and
optimality certificates.

Covering walks with turn costs arise, for example, in milling
\cite{turn}. Here local travel costs depend on the direction of traversal,
and the two prize windows depend on first visits. The geometric calculation
uses the frontier method for representing many subgraphs by their common
behavior across a cut \cite{frontier}. Enumeration of words in regular
languages has a separate algorithmic literature \cite{ackerman,radix}. In our
finite transducer, an input can emit no letter, and many accepting paths
can emit the same word. Our recurrence uses the familiar technique of
evaluating a shared derivation structure with different operations
\cite{semiring}. The bound in Section~\ref{sec:alg} exploits cancellation
of a fixed prefix to control the number of entries at each state.

\section{Specification and measurements}
\label{sec:spec}
Let $s_0$ be the machine state at the first active input of board 21.
We obtain it by powering on the model with the four specified program
chips and DIP byte \texttt{0xc9}, starting a game and applying the 20
archived input sequences in order. The \repo{tools/rom.py}{chip manifest} checks
the size and digest of each chip. The initial score on the target
board is 52,200. All comparisons below use this same prelude. A claim
about another entry state would need a separate argument.

An \emph{input sequence} specifies one joystick setting per active period. For each input choose one element of
$A=\{\bot,\mathrm U,\mathrm L,\mathrm R,\mathrm D\}$, where $\bot$ is
neutral. There are no restrictions on reversing or using a game quirk
achievable with these inputs. The model holds each choice for one period.
The first input, numbered 0, produces sample 1. The hardware driver
\cite{mame} specifies a 3.072 MHz CPU and a 6.144 MHz pixel clock
with $384\cdot264$ clocks per video period. Thus each period takes
50,688 processor T-states, or $0.0165$ seconds. The cost ends with the sample at
which the final dot is credited. We exclude simultaneous directions and
changes within a period.

The goal is a deathless first clear of all 244 dots, including the four
energizers, with both 5,000-point keys. A successful replay earns
$240\cdot10+4\cdot50+2\cdot5000=12,600$ points. The
\repo{src/judge.rs}{monitor} reads play phases, death status, dot count
and score events. It remembers a failure permanently. The use of these
samples to recognize the intended events is part of the machine
assumption below. In particular a later respawn cannot repair a failure.

\paragraph{Routes and controls.}
The starting tile is $(13,24)$, with the horizontal coordinate increasing
to the right and the vertical coordinate increasing downwards. Record a
letter in $\Sigma=\{\mathrm R,\mathrm D,\mathrm L,\mathrm U\}$ for every
sampled crossing. A stay emits the empty word $\epsilon$. For a successful
input sequence $p$, write $w(p)$ for the concatenation and $M(p)$ for the multiset of
undirected edges traversed from the fixed start. We call $w$ a route and
group routes with equal $M$ into a family. Our winning words do not use
the tunnel wrap. The number of switches is
\begin{equation}\label{eq:switch}
 c(p)=\sum_{i=1}^{|p|-1}[p_{i-1}\ne p_i].
\end{equation}
The initial setting is free. A release counts as a change, and
a reversal of sampled heading is a separate statistic.

\section{Geometry before simulation}
\label{sec:geometry}
The layout graph has 300 floor tiles and 320 undirected edges, including
one optimistic edge across the tunnel. Of the tiles, 244 carry a dot at
the start. If the objective is just to visit every required tile, the
minimum computed length is 291 edges. A rooted connectivity integer
program and a separate integer frontier calculation agree on this
relaxation \cite{archive}. The following filters use more information
than an edge count. We describe their premises because their validity
for every possible execution is central to the lower bound.

\subsection{A directed cost for each turn}
Use the machine's within-tile coordinates, in which horizontal residues
increase to the left. At entry the transverse coordinate is 4. In a
charged step, the selected coordinate changes by one and the other
moves one pixel toward 4 if necessary. Permit an immediate reversal.
In this local model a right-side entrance has coordinates $(0,4)$,
a left-side entrance $(7,4)$, a top entrance $(4,0)$ and a bottom
entrance $(4,7)$. Table~\ref{tab:turn} gives the lower costs from a
side of entry to an exit, including the step across the boundary.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrr}
\toprule
Entry $\backslash$ exit & Right & Down & Left & Up\\
\midrule
Right & 1&4&8&5\\
Down  & 5&1&4&8\\
Left  & 8&4&1&5\\
Up    & 5&8&4&1\\
\bottomrule
\end{tabular}
\caption{Directed costs $C(a,b)$ in charged steps. A final dot on arrival
requires no exit. A straight traversal costs eight, but a return can cost one.}
\label{tab:turn}
\end{table}

For example, from $(0,4)$ it takes at least four downward steps to
cross the bottom and at least five upward steps to cross the top.
The transverse coordinate can reach 4 during this motion. The local
invariant $|x-4|+|y-4|\le4$ holds at entry and before departure.
For an outward move increasing the first absolute difference, either the
other difference decreases or it is already zero. Applying the same
argument with the coordinates exchanged proves alignment on departure.
The \repo{lean/Corners.lean}{local inequalities} also allow specified
extra motion toward a closed side. Two observed three-pixel updates
\cite{archive} make a blanket two-pixel displacement bound per frame
unsafe. Applying the table to the whole search requires that every
actual leg obey its lower cost, including any exceptional update.

\subsection{Time budgets and expiring prizes}
Write $F$ for the deadline in frames. The movement hypothesis supplies two
half-period slots per frame. Charge two startup slots, two for each dot
pause and five more for each energizer pause. No pause after the last dot
need finish. In any interval with $k$ eligible slots the opportunity bound
is $B(k)=\lceil 9k/16\rceil$. This follows for a schedule given by successive
differences of $B$ from $B(j+k)-B(j)\le B(k)$, even if walls waste
opportunities. The identification of this clock with program behavior
is a hypothesis. With $e=4$ for an ordinary last dot and $e=3$ for a
last energizer, the movement budget is
\begin{equation}\label{eq:cap}
 b(F,e)=B(2F-2-2\cdot243-5e).
\end{equation}
All deadlines considered here have nonnegative arguments.
At $F=2226$, the two budgets are 2,219 and 2,222 steps.
At $F=2227$ they increase to 2,220 and 2,223. This small change is
enough to alter the set of possible openings substantially.

The keys appear after dots 70 and 170. For the fixed prelude we use the
following latest allowed collection frame for a trigger at $t$, allowing
a pickup on the removal frame itself.
\begin{equation}\label{eq:expiry}
 E(t)=t+600-((t+600-54)\bmod 60).
\end{equation}
It is the last tick congruent to 54 modulo 60 at or before $t+600$.
It is nondecreasing and $541\le E(t)-t\le600$. Let
$L(0)=0$ and $L(d)=\lfloor16(d-1)/9\rfloor+1$ for $d>0$.
This is the least number of eligible slots for $d$ opportunities.

\begin{lemma}\label{lem:window}
Fix a threshold $h\in\{70,170\}$. Suppose a retained walk gives lower
bounds $P$ on steps through pickup, $P-S$ from trigger to pickup, and
$D-S$ from trigger to finish, with $S\le P\le D$. Suppose at least
$n\ge h$ dots, including $q$ energizers, have had their pauses paid by
pickup. Assume at least $n-h$ post-trigger dot pauses before pickup.
With the slot model above, define
\begin{align}
 \delta&=\left\lceil\frac{L(P-S)+2(n-h)}{2}\right\rceil, &
 U&=F-\left\lceil\frac{L(D-S)+2(243-h)}{2}\right\rceil,\label{eq:window}\\
 V&=\left\lceil\frac{2+L(P)+2n+5q}{2}\right\rceil.\nonumber
\end{align}
A feasible pickup requires $\delta\le600$, $U\ge1$ and $V\le E(U)$.
\end{lemma}
\begin{proof}
At most one extra slot of the trigger frame can remain after the trigger.
Its own two-slot pause more than offsets this slot and is omitted from
both interval charges. Before pickup, pay for at least $P-S$ steps and
$n-h$ further dot pauses. This gives the lower bound $\delta$ on elapsed
frames. Through the finish the same argument charges $D-S$ steps and
the pauses of dots $h+1,\ldots,243$. Thus the trigger frame is at most
$U$. From the start, the startup cost and the compulsory pauses bound
the pickup frame below by $V$. Apply monotonicity of~\eqref{eq:expiry}.
\end{proof}

The use of differences in this lemma requires care. Subtracting two
independent lower bounds need not give a lower bound on the intervening
cost. Here $S,P,D$ are cumulative sums along the same retained walk.
We mark the entrance on which the reduced walk sees its $h$th distinct
dot. Every distinct dot in that prefix has already been visited in the
original walk by the corresponding entrance. The actual trigger can
therefore be earlier. Retained turns from this entrance onward give
the interval charges. An opening with fewer than $h$ dots after
reduction has no such mark and requires a restoration test.

\subsection{Removing and restoring short excursions}
Represent an ordinary immediate return by $u,v,u$, where $v$ has
another visit. Retain the first entrance to $u$ and join its incident
turns. We protect the start, designated pickup visits and the final dot.
This reduction applies to ordinary turns within a leg. Initial
bounces and the empty pickup connections are handled separately. Let $a,b$
be the exterior sides at $u$ and $d$ the side toward $v$. Restoring the
return adds
\begin{equation}\label{eq:restore}
 \Delta=C(a,d)+1+C(d,b)-C(a,b)\ge1 .
\end{equation}
Indeed, the middle turn returns through its entrance, and the directed
triangle inequality follows by checking the four possible intermediate
sides in Table~\ref{tab:turn}. The comparison is local. It preserves
coverage of the deleted tip but can postpone its first visit.

\begin{lemma}\label{lem:credit}
Split the walk at the two pickups. Suppose the reduced first and last
legs account for $f$ and $l$ first visits, respectively. The number $r$ of
deleted returns satisfies
\[
 f\le169,\qquad r\ge\max\{0,70-f,l-74\}.
\]
\end{lemma}
\begin{proof}
Each deletion can postpone the first visit of at most one dot, at its
tip. The first leg can lose at most $r$ such visits and cannot gain any.
The last can gain at most $r$. Before deletion the first count is in
$[70,169]$ and the last is at most $244-170=74$. A single deletion
can affect both counts, so the two deficits need not be additive.
\end{proof}

In restoring an opening, keep the set of distinct newly credited dots.
Combining two subexcursions takes the union of their sets. If $c$ extra
steps have produced $z$ new dots, $c-z$ cannot decrease upon further
insertion by~\eqref{eq:restore}. Given slack $b$ and a deficit of $h'$
dots, we can stop when $c-z>b-h'$. For a feasibility bound we retain
the lowest cost per identical set and residual turn. To enumerate
orders we retain the backpointers for all affordable restorations.
This distinction recurs in the temporal search.

\subsection{The frontier calculation}
\label{sec:frontier}
Replace the empty approach to each pickup and the subsequent departure
by connections to a hub. From the start the first dot is at $(12,24)$ or $(15,24)$, costing at
least eight or nine steps respectively. The six initially dotted tiles incident to
the central empty region are, in order $A$ through $F$,
\[
 (12,9),\ (15,9),\ (6,15),\ (21,15),\ (9,21),\ (18,21).
\]
A shortest-path calculation on tiles with an entry side prices each
directed connection through empty tiles to or from the pickup pixel.
There are $6^4$ ordered choices of four ends, but only
$\binom{9}{4}=126$ multisets. The code ABFFL, for example, denotes
the multiset $A,B,F,F$ and a left opening. It does not prescribe the
order of those four ends.

A spatial sweep processes the tiles one at a time. For a candidate
multiplicity of each edge, pair incident traversal ends into local
turns. The state across the cut records which unfinished ends are
joined by paths in the processed region, and which attach to the start,
a hub end or the finish. Reject an isolated cycle, which cannot be
joined to the remaining walk. Enforce visitation of every required
tile. At completion the paths must
connect start to hub, hub to hub and hub to finish. Concatenating
them at the hub gives a single walk. A symmetric relaxation charges the cheaper orientation of each
turn. Its minimum cost at a cut bounds the cost of reaching that
connectivity pattern. Retain the alternative incoming transitions, since
the cheapest unoriented realization can be incompatible with a later
choice of direction.

A reverse sweep assigns directions and one of three legs to the wires,
respecting the start, finish and four pickup roles. A tile is credited
to the earliest incident leg. Extend the label by the first and last
counts of Lemma~\ref{lem:credit}. For the first window, project onto the
directed turns in the opening, preserving the remaining label and the
permutations of parallel copies. Two partial assignments with identical
observed turns and continuation data give the same tests on the opening.
The cheaper one leaves at least as much budget. This dominance applies
to the feasibility test. It does not justify dropping the more expensive
orders from the enumeration.

\paragraph{Bounding multiplicity.}
One cannot impose a two-copy cap on every edge of a timed route.
To obtain a relaxation, partition the ordinary graph into corridors
at junctions and hub ends. If a corridor has three full passages,
two run in the same direction. In the symmetric relaxation, delete
those two passages and reverse the intervening walk. The third passage
still visits the interior. Symmetry preserves the internal costs on
the reversed part, and triangle inequalities bound the joined turns.
If $m$ is the sum of the cheaper turn costs internal to the corridor,
the saving is at least $2m$. This operation need not preserve prize
times or the orientation of a feasible play.

The \repo{research/ordered.md}{corridor calculation} gives 56 corridors
with $m\ge16$. The relaxed floor 2,125 and the larger 2,228-frame budget
of 2,224 rule out four such savings, since $2125+4\cdot32>2224$.
The implementation uses stronger case-specific bounds to handle
repeated passages. Its \repo{research/trigger.md}{repeated-corridor
audit} reports 16,496 two-pair cases, including repeated indices.
For the remaining cases it forces extra lanes through designated
corridors and prices the resulting sweeps. The completeness of these
case reductions, including partial excursions and exceptional
multiplicities, is an explicit computational dependency. For example, for distinct pairs still unresolved after
the savings test the audit uses 1,384 directed sweeps with both
extra lanes required. For the 12 remaining repeated indices it
requires five or six passages of a single corridor in a symmetric
sweep. The elementary saving argument by itself would not justify
the case list.

\paragraph{From labels to words.}
The surviving 53 cases in the 2,228-frame calculation give 2,106
projected labels. For a long enough opening, split it at the arrival
on dot 70 and minimize the remaining price to pickup. The resulting
delay test eliminates 1,104 labels. Reconstruct compatible orders from
the retained turns, restore short openings and apply both prize windows.
At a particular deadline, the result is a set of opening records
(Table~\ref{tab:budgets}). A record can admit many crossing words.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
Deadline & Ordinary cap & Energizer cap & Openings & Short openings\\
\midrule
2,220 & 2,212 & 2,215 & 0 & 0\\
2,221 & 2,213 & 2,216 & 84 & 0\\
2,224 & 2,217 & 2,220 & 1,220 & 7\\
2,225 & 2,218 & 2,221 & 1,926 & 27\\
2,226 & 2,219 & 2,222 & 2,863 & 41\\
2,227 & 2,220 & 2,223 & 4,709 & 68\\
2,228 & 2,221 & 2,224 & 6,777 & 95\\
\bottomrule
\end{tabular}
\caption{Budgets from~\eqref{eq:cap} and recorded projections after
the opening tests. Short openings have fewer than 70 dots before
restoration and are included in the preceding column.}
\label{tab:budgets}
\end{table}

The last spatial stage expands the remaining turns, allowing short
returns and alternative connections through empty tiles. Small groups
use explicit words. Large groups share suffixes in an acyclic graph.
On union, retain all child directions and terminal markers, take the least
remaining price and weaken conflicting pickup requirements. For the compressed expansion
with at most eight spare steps, a return costs at least one and nesting
through a different side costs at least eight more by
Table~\ref{tab:turn}. Nesting through the same side simply repeats
a pair of crossings. Hence a sequence of simple returns suffices in
this case. The graph even allows a proposed return through a wall,
leaving the simulator to reject it. This can admit infeasible words. Requiring a pickup that only some branches need could lose a feasible word. Full details of the
case generation and the separate checks for the two graph constructions
are in the \repo{research/trigger.md}{search report}.

\section{A temporal search with a fixed deadline}
\label{sec:search}
At frame $t$ a retained record comprises a machine state, an objective
monitor and a node of the crossing graph. The machine includes registers,
memory, board state, interrupt state and clock information. One record
can represent several concrete states. This requires a justification
that they have equivalent relevant futures. Agreement on the current
position, score or visible maze alone would be insufficient.

Start at the graph root. At each record try all five inputs. Execute
a period, update the monitor and discard a dead successor. If a crossing
occurred, follow its indicated edge and check any pickup required
before leaving the previous tile. An unmarked visit to the prize tile
is permitted where the graph allows one. An exclusion run aborts on
a live barrier endpoint before applying the distance filter there.
The enumerating run checks that a winning terminal is on the last
layer. Unexpected clears, a state cap or a truncated computation cannot
supply an exclusion.

\paragraph{Pricing the remainder.}
Let $d$ be the current number of eaten dots, $q$ the energizers already
eaten and $e$ the compulsory total of earlier energizers for this group.
For a live unfinished branch, an optimistic number of remaining slots is
\begin{equation}\label{eq:remaining}
 k=\max\{0,2(F-t)-2(243-d)-5\max(0,e-q)\}.
\end{equation}
We drop any outstanding pause. If the last-dot type is uncertain we
use the smaller compulsory count. A lower bound on remaining motion is
the minimum, over allowed exits, of the distance to the exit plus the
stored price of the corresponding child. When a visit requires a
pickup, include the approach to the pickup pixel and start the
departure there. A price greater than $B(k)$ eliminates the branch.

A way to audit a proposed price $h$ is to check $h=0$ at accepted
terminals and $h(u)\le c(u,v)+h(v)$ on each admissible arc, where $c$
is a lower travel cost. Summing along a suffix proves the claimed bound.
If the bound depends on a visit obligation, the state in this inequality
must carry that obligation. The \repo{lean/Price.lean}{price checker}
includes a version with marked visits. Soundness on a supplied graph
and coverage of all required walks by that graph are different questions.

\paragraph{Sharing a future.}
Merge two crossing nodes when they have the same terminal flag, price,
pickup obligation and children after merging their descendants. In
one explicit group at 2,225 frames, this reduces a tree of 365,651,816
nodes to 6,435 rows. At a fixed time, require equality also of the
monitor and normalized machine state. For existence it suffices to
retain one prefix. To count or optimize inputs we preserve every
incoming choice and share the outgoing transitions.

The \repo{src/orbit.rs}{machine reduction} uses a four-instruction
idle loop lasting 37 T-states. At the first boundary the program checks
entry into the loop. It requires an unchanged board throughout the loop,
a return to the same state and an enabled interrupt. The next input
replaces the port values. The Z80 interrupt in mode 2 \cite{z80} saves the program counter.
In the modeled state this overwrites two specified stack
bytes before reading them. Different phases can push different return
addresses, so their subsequent executions must be compared. For each
input the program checks all four phases, requiring identical normalized
successors and return to the loop with over 74 T-states to spare.
It can share a segment of execution across phases if only the two saved
bytes differ and neither is accessed, including through address aliases.
A failed equivalence check aborts the run. This technique requires a
board model in which the residual clock affects instruction scheduling
but cannot be read by the instructions.

\subsection{When the lower bound transfers}
Call a group a set of permitted crossing prefixes with marked visits,
an admissible remaining price and a stopping rule. The rule can require
reaching just a prefix of a proposed winning walk. The following
statement isolates the obligations of a computation using such groups.

\begin{theorem}[Coverage and exclusion]\label{thm:transfer}
Fix a deadline $F$ and the start and objective of Section~\ref{sec:spec}.
Assume the following conditions.
\begin{enumerate}
\item Every winning play of length at most $F$ projects to a walk in
the layout. All crossings are visible, at most one per sample, with
the tunnel represented consistently. Dots are credited on first entry.
Pickups occur at pixel $(128,148)$ at sample boundaries, the first
after 70 to 169 dots and the second after at least 170. A new dot
intervenes and another follows the second pickup.
\item Such walks satisfy the motion and pause bounds, including entry,
partial turns and exceptional displacements, and the expiry bound
\eqref{eq:expiry}. The spatial enumeration covers every walk satisfying
these constraints up to a specified prefix endpoint or its finish. For a covered
walk at least one group preserves all needed visits and crossing
prefixes together, and its prices lower-bound the corresponding
remaining motion.
\item Each group's root represents the specified start. For each
retained representative and each legal input the simulated transition
has the same emissions and monitor events as the represented executions.
Every continuing successor is represented at the next layer unless
excluded by death, a violated group constraint or a sound time test.
Every success and every live group endpoint is reported when reached.
The monitor recognizes first success and irreversible failure correctly.
\end{enumerate}
If every group exhausts with no reported success or live endpoint
through $F$, no such play exists. If instead a group is searched to
completion for enumeration, recording all action arcs, its graph
contains the input sequence and word of every win covered through its
finish by that group.
\end{theorem}

\begin{proof}
Take a putative winning sequence and choose a single covering group
from the first two conditions. Induct on the number of inputs processed
before the first endpoint or finish. At the root the claim holds by
initialization. The next input cannot fail the monitor. Its emission
is the required crossing or silence, and its visit satisfies the group
constraint. Its actual remaining motion is at least the price and at
most the remaining allowance. Thus it cannot fail the time test.
The third condition supplies a report or a representative at the next
layer, even when several prefixes merge. This proves the induction.
The endpoint or win forces a report, contradicting exhaustion. In the
enumerating case the retained arcs concatenate, preserving each action
and emission through success.
\end{proof}

To infer equality of word sets it also suffices to replay one winning
input sequence per reported word. To transfer \emph{numbers of inputs}
or their exact costs, every accepted action path must be realizable with
its stated output, and duplicate sequences across groups must be handled.
Only one group accepts here. The largest open obligations
are the universal projection and motion claims, coverage by the geometric
case reductions and the correspondence of the normalized simulator to
the machine. An exploit that invalidates an assumption could change the
optimum.

\section{Counting routes and minimizing control changes}
\label{sec:alg}
The following problem can be studied independently of the simulation.
Let $G_0$ be a layered graph with root $r$ at time zero and an accepting
sink $z$ at time $T>0$. Each arc goes to the next layer and carries an
action $a\in A$ and an output $\lambda\in\Sigma\cup\{\epsilon\}$.
At most one arc leaves a given vertex for a given action. Missing
actions reject. Different actions can have identical outputs and targets.
Delete vertices unreachable from $r$ or unable to reach $z$, and their
incident arcs, to get $G$. If the root disappears, return the empty set.

For a vertex $v$ let $L(v)$ be the set of outputs of paths from $v$ to
$z$. With $\lambda S=\{\lambda w:w\in S\}$ the recursion is
\begin{equation}\label{eq:language}
 L(z)=\{\epsilon\},\qquad
 L(v)=\bigcup_{v\xrightarrow{a,\lambda}u}\lambda L(u)
 \quad(v\ne z).
\end{equation}
Set union forgets multiplicities. For example, two actions L and U
could both emit nothing and lead to a common state whose only winning
continuation is U. There is one word, possibly empty, and two successful
input sequences. Only UU has no change. The first action of the suffix
matters whenever a prefix is attached.

For each $w\in L(v)$ and possible first action $a$ store a triple
$(N,m,Q)$ giving the number of input sequences, the minimum of
\eqref{eq:switch} and the number attaining it. At the sink use the
single entry $(\epsilon,*)\mapsto(1,0,1)$ with $*\notin A$. The sentinel
differs from neutral. For an arc $v\xrightarrow{a,\lambda}u$ and an
entry $(w,b)\mapsto(N,m,Q)$ at $u$, contribute
\begin{equation}\label{eq:change}
 (\lambda w,a)\ \longmapsto\
 \bigl(N,\,m+[b\ne *\ \text{and}\ b\ne a],\,Q\bigr).
\end{equation}
For contributions indexed by $i$ with the same key, store
\begin{equation}\label{eq:combine}
 N=\sum_i N_i,\qquad m=\min_i m_i,\qquad Q=\sum_{i:m_i=m}Q_i.
\end{equation}
Keep one pointer to a minimizing arc and child entry. At the root
combine all entries for a word by~\eqref{eq:combine}, with no charge
for the initial action.

\begin{theorem}\label{thm:enumerate}
Let $K=|L(r)|$, $a_0=|A|\ge1$, and write $V_0,E_0,V,E$ for the
vertex and arc counts before and after trimming. Equations
\eqref{eq:change} and~\eqref{eq:combine} compute the exact three
statistics for each output word and recover a minimizing input sequence.
For $K>0$ the computation takes
\[
 O\bigl(V_0+E_0+a_0 K(V+E)+KT\bigr)
\]
expected dictionary and arithmetic operations, including writing one
witness per word. The stored tables and interned words need
$O(a_0 K V)$ entries in addition to the graph. Counts use
$O(1+T\log(a_0+1))$ bits each.
\end{theorem}
\begin{proof}
Trimming removes no accepting path. At a vertex, partition its
successful action sequences by their first arc and the first action
and word of the remaining suffix. These classes are disjoint by
determinism. Within a class prepending changes every cost by the
same amount. Induction from the sink now proves the formulas, including
the count of minima and the witness pointer.

For each retained vertex $v$ fix just one path from $r$ to $v$ with
output $x$. The map $w\mapsto xw$ sends $L(v)$ into $L(r)$ and is
injective by left cancellation, even when different paths emit
different numbers of letters. Consequently $|L(v)|\le K$ and each
table contains at most $a_0 K$ entries. This bound can fail without
reachability.

Trim with two linear graph traversals. Give $\epsilon$ a fixed
identifier. Intern a nonempty word by the pair consisting of its first
letter and the identifier of its tail. A silent arc reuses the
identifier. Prepending takes expected constant time with hashing and
exact key comparisons. Each new word is retained at some vertex.
Scanning each arc once per child entry gives the claimed bound.
Pointers recover a witness in $T$ steps. Counts are bounded by
$a_0^T$, giving the stated bit length.
\end{proof}

The bound counts operations on integers of the indicated size. The
reference Python implementation favors simplicity and materializes
strings and witnesses, which can cost a further factor of $T$ in copying.
A graph intended only for~\eqref{eq:language} can coalesce duplicate
arcs and bypass a sole silent successor. Doing so before
\eqref{eq:change} could remove both choices and switch costs.

\section{Results}
\label{sec:results}
\subsection{From two adjacent deadlines to one graph}
At 2,226 frames the temporal search recorded 16 groups after splitting
some pickup requirements. Their 17,568 layers account for 68,179,790
state--input pairs, including 508,085 death flags and no invalid score
transitions. The last surviving group, ABFFL-0, had 72 representatives
after frame 2,200. All 360 choices set the death flag at frame 2,201
before any crossing or time check. This is the last step in the
conditional exclusion through 2,226. No appeal to continued play
after death or to the state at exactly 2,226 is needed.

For 2,227 frames group the 4,709 opening records by connection multiset
and opening direction, before splitting visits. Twelve of the 13 groups,
covering 3,365 records, are excluded by earlier computations. Reuse of
a looser deadline requires checking inclusion of the tighter openings
and allowances. The \repo{routing/coverage.py}{coverage calculation}
does this with the 2,228-frame searches. The remaining 1,344 records
belong to ABFFL. Its graph of 34,247 crossing rows admits 841,599,591,336
strings before simulation. One obtains this number by adding the
terminal indicator and the counts of all children, once per direction.
It includes strings that no input sequence realizes.

Table~\ref{tab:outcomes} partitions the attempts in the final temporal
search. Its 28,110,165 parent records include the root. Each stores
five 32-bit words, one per input, for a total of 562,203,300 bytes.
A zero rejects. Otherwise the high three bits specify silence or a
direction and the low 29 bits specify a one-based target or the
success marker $2^{29}-1$. Of the last 56 parents' 280 actions, 128
win and 152 miss the deadline.

\begin{table}[ht]
\centering
\begin{tabular}{lr}
\toprule
Outcome at 2,227 frames & State--input pairs\\
\midrule
Death & 1,097,784\\
Crossing or pickup constraint violated & 445,197\\
Insufficient time & 36,202,735\\
Existing successor & 74,694,817\\
New successor & 28,110,164\\
Success & 128\\
\midrule
Total & 140,550,825\\
\bottomrule
\end{tabular}
\caption{The ABFFL enumeration. A successful action can be reached
by many different input prefixes.}
\label{tab:outcomes}
\end{table}

Trimming leaves 65,446 parents and 251,523 arcs, including actions
with a common output and target. Figure~\ref{fig:width} illustrates
the reduction. At the widest layer, after 1,315 frames, just 24 of
107,140 parents can win. The largest number that can win at any one
layer is 223, after 1,714 frames. This hindsight calculation uses
future outcomes that were unavailable in the forward search.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.00256in,y=0.34in,
full/.style={draw=blue!60!black,line width=.72pt},
live/.style={draw=orange!65!black,line width=.78pt}]
\foreach \j in {0,...,5}{
 \draw[black!16] (0,\j)--(2226,\j);
 \node[left,font=\small] at (0,\j) {$10^{\j}$};}
\foreach \j in {0,400,800,1200,1600,2000,2226}{
 \draw ( \j,0)--(\j,-.1);
 \node[below,font=\small] at (\j,-.1) {\j};}
\draw (0,5.2)--(0,0)--(2226,0);
\draw[full] plot coordinates {
(0,1.47712)
(10,2.55388)
(20,2.55871)
(30,2.44716)
(40,2.56585)
(50,2.36173)
(60,3.06595)
(70,2.66932)
(80,2.49136)
(90,2.37291)
(100,2.35025)
(110,2.94694)
(120,2.64246)
(130,2.79588)
(140,3.07225)
(150,2.98588)
(160,2.79169)
(170,2.85491)
(180,2.80414)
(190,2.72997)
(200,2.63448)
(210,2.81358)
(220,2.84323)
(230,2.79657)
(240,2.55871)
(250,2.75358)
(260,3.00346)
(270,2.60746)
(280,2.57054)
(290,2.52244)
(300,2.30535)
(310,2.31806)
(320,2.33846)
(330,2.35025)
(340,2.57749)
(350,2.43136)
(360,2.42325)
(370,2.69897)
(380,3.01703)
(390,2.54033)
(400,2.42975)
(410,2.62014)
(420,2.67578)
(430,2.76938)
(440,2.82347)
(450,3.11893)
(460,2.88762)
(470,2.78533)
(480,3.23274)
(490,2.78176)
(500,2.85854)
(510,2.80277)
(520,2.74351)
(530,3.57299)
(540,2.82413)
(550,2.83948)
(560,2.87737)
(570,2.84386)
(580,3.41797)
(590,3.48940)
(600,3.78930)
(610,3.80085)
(620,3.96844)
(630,4.20093)
(640,4.19662)
(650,4.11641)
(660,4.14814)
(670,4.12551)
(680,4.15217)
(690,4.13040)
(700,3.98164)
(710,4.01267)
(720,4.02185)
(730,4.01296)
(740,3.84960)
(750,3.93807)
(760,4.02049)
(770,4.15509)
(780,4.11488)
(790,4.15803)
(800,3.99909)
(810,4.11200)
(820,3.96652)
(830,4.11421)
(840,3.97243)
(850,4.05250)
(860,4.13446)
(870,4.04968)
(880,4.02230)
(890,4.00156)
(900,3.97955)
(910,3.98358)
(920,4.01903)
(930,3.92148)
(940,3.75358)
(950,3.82053)
(960,3.84330)
(970,3.82465)
(980,4.11468)
(990,3.94635)
(1000,4.16489)
(1010,3.92967)
(1020,3.97202)
(1030,3.93827)
(1040,4.34756)
(1050,4.00355)
(1060,4.02955)
(1070,3.94532)
(1080,3.94552)
(1090,3.94655)
(1100,4.01536)
(1110,3.98245)
(1120,4.08332)
(1130,3.96764)
(1140,4.06416)
(1150,3.93902)
(1160,4.02243)
(1170,4.06371)
(1180,3.97946)
(1190,3.97804)
(1200,4.04139)
(1210,4.60872)
(1220,3.91334)
(1230,3.90779)
(1240,3.91703)
(1250,4.30458)
(1260,4.52840)
(1270,4.57749)
(1280,4.74763)
(1290,4.93844)
(1300,4.93487)
(1310,5.02995)
(1320,4.97384)
(1330,4.84642)
(1340,4.82600)
(1350,4.87136)
(1360,4.82089)
(1370,4.86490)
(1380,4.87400)
(1390,4.71390)
(1400,4.70446)
(1410,4.84774)
(1420,4.65560)
(1430,4.61305)
(1440,4.63896)
(1450,4.72229)
(1460,4.74475)
(1470,4.73308)
(1480,4.79351)
(1490,4.76720)
(1500,4.82041)
(1510,4.60747)
(1520,4.59745)
(1530,4.55794)
(1540,4.74020)
(1550,4.50466)
(1560,4.50307)
(1570,4.53056)
(1580,4.58040)
(1590,4.38890)
(1600,4.46076)
(1610,4.46013)
(1620,4.50501)
(1630,4.46967)
(1640,4.56618)
(1650,4.83718)
(1660,4.89737)
(1670,4.71075)
(1680,4.53882)
(1690,4.53970)
(1700,4.41908)
(1710,4.79445)
(1720,4.30630)
(1730,4.31016)
(1740,4.30647)
(1750,4.26257)
(1760,4.25285)
(1770,4.20583)
(1780,4.11737)
(1790,4.23634)
(1800,4.13357)
(1810,4.20718)
(1820,4.11843)
(1830,4.15186)
(1840,4.19576)
(1850,4.06517)
(1860,4.10975)
(1870,4.50876)
(1880,4.15369)
(1890,4.08461)
(1900,4.21690)
(1910,4.05277)
(1920,4.04427)
(1930,4.08304)
(1940,4.04995)
(1950,4.25852)
(1960,3.99167)
(1970,4.00702)
(1980,3.97109)
(1990,3.80632)
(2000,3.61204)
(2010,3.60217)
(2020,3.61002)
(2030,3.65427)
(2040,3.92758)
(2050,3.74974)
(2060,3.74726)
(2070,3.75853)
(2080,3.61479)
(2090,3.68708)
(2100,3.53441)
(2110,3.51335)
(2120,3.38987)
(2130,3.37254)
(2140,3.39550)
(2150,3.09587)
(2160,3.20763)
(2170,3.23096)
(2180,3.18213)
(2190,3.29776)
(2200,2.80277)
(2210,1.66276)
(2220,1.74819)
};
\draw[live] plot coordinates {
(0,0.69897)
(10,1.27875)
(20,1.07918)
(30,1.07918)
(40,1.17609)
(50,1.07918)
(60,1.64345)
(70,1.07918)
(80,1.07918)
(90,1.00000)
(100,1.49136)
(110,1.62325)
(120,1.00000)
(130,1.17609)
(140,1.25527)
(150,1.25527)
(160,1.07918)
(170,1.47712)
(180,1.36173)
(190,1.07918)
(200,1.30103)
(210,1.17609)
(220,1.07918)
(230,1.14613)
(240,1.07918)
(250,1.41497)
(260,1.32222)
(270,1.00000)
(280,1.00000)
(290,1.00000)
(300,1.00000)
(310,1.00000)
(320,1.00000)
(330,1.00000)
(340,1.30103)
(350,1.07918)
(360,1.17609)
(370,1.07918)
(380,1.51851)
(390,1.07918)
(400,1.07918)
(410,1.17609)
(420,1.30103)
(430,1.25527)
(440,1.25527)
(450,1.30103)
(460,1.25527)
(470,1.25527)
(480,1.25527)
(490,1.17609)
(500,1.17609)
(510,1.17609)
(520,1.17609)
(530,1.81954)
(540,1.17609)
(550,1.17609)
(560,1.17609)
(570,1.25527)
(580,1.66276)
(590,1.25527)
(600,1.25527)
(610,1.25527)
(620,1.39794)
(630,1.25527)
(640,1.25527)
(650,1.07918)
(660,1.17609)
(670,1.17609)
(680,1.17609)
(690,1.25527)
(700,1.25527)
(710,1.25527)
(720,1.25527)
(730,1.30103)
(740,1.30103)
(750,1.30103)
(760,1.30103)
(770,1.30103)
(780,1.36173)
(790,1.38021)
(800,1.38021)
(810,1.57978)
(820,1.41497)
(830,1.61278)
(840,1.50515)
(850,1.43136)
(860,1.14613)
(870,1.30103)
(880,1.36173)
(890,1.39794)
(900,1.39794)
(910,1.39794)
(920,1.25527)
(930,1.30103)
(940,1.38021)
(950,1.38021)
(960,1.36173)
(970,1.38021)
(980,1.38021)
(990,1.38021)
(1000,1.38021)
(1010,1.30103)
(1020,1.38021)
(1030,1.67210)
(1040,1.84510)
(1050,1.38021)
(1060,1.38021)
(1070,1.38021)
(1080,1.38021)
(1090,1.38021)
(1100,1.38021)
(1110,1.38021)
(1120,1.30103)
(1130,1.30103)
(1140,1.30103)
(1150,1.30103)
(1160,1.30103)
(1170,1.30103)
(1180,1.30103)
(1190,1.30103)
(1200,1.80618)
(1210,1.71600)
(1220,1.30103)
(1230,1.30103)
(1240,1.30103)
(1250,1.41497)
(1260,1.27875)
(1270,1.38021)
(1280,1.38021)
(1290,1.38021)
(1300,1.38021)
(1310,1.38021)
(1320,1.38021)
(1330,1.38021)
(1340,1.30103)
(1350,1.30103)
(1360,1.30103)
(1370,1.38021)
(1380,1.47712)
(1390,1.47712)
(1400,1.47712)
(1410,1.47712)
(1420,1.56820)
(1430,1.59106)
(1440,1.59106)
(1450,1.62325)
(1460,1.69897)
(1470,1.55630)
(1480,1.68124)
(1490,1.69020)
(1500,1.66276)
(1510,1.57978)
(1520,1.56820)
(1530,1.51851)
(1540,1.60206)
(1550,1.57978)
(1560,1.55630)
(1570,1.43136)
(1580,1.54407)
(1590,1.46240)
(1600,1.71600)
(1610,1.55630)
(1620,1.62325)
(1630,1.77085)
(1640,1.81954)
(1650,1.99123)
(1660,1.95424)
(1670,1.95424)
(1680,1.87506)
(1690,1.97313)
(1700,1.95424)
(1710,2.34830)
(1720,1.95424)
(1730,1.95424)
(1740,1.95424)
(1750,1.95424)
(1760,1.95424)
(1770,1.87506)
(1780,1.87506)
(1790,1.97772)
(1800,1.97772)
(1810,1.93450)
(1820,1.87506)
(1830,2.06070)
(1840,1.95424)
(1850,1.95424)
(1860,1.87506)
(1870,2.25768)
(1880,2.03342)
(1890,1.81954)
(1900,1.97772)
(1910,1.81954)
(1920,1.97772)
(1930,1.81954)
(1940,1.81954)
(1950,2.12710)
(1960,1.74036)
(1970,1.74036)
(1980,1.74036)
(1990,1.60206)
(2000,1.47712)
(2010,1.47712)
(2020,1.47712)
(2030,1.47712)
(2040,1.68124)
(2050,1.68124)
(2060,1.69897)
(2070,1.68124)
(2080,1.62325)
(2090,1.62325)
(2100,1.71600)
(2110,1.55630)
(2120,1.55630)
(2130,1.56820)
(2140,1.56820)
(2150,1.56820)
(2160,1.56820)
(2170,1.54407)
(2180,1.54407)
(2190,1.50515)
(2200,1.53148)
(2210,1.53148)
(2220,1.55630)
};
\draw[full] (140,5.7)--(265,5.7);
\node[right,font=\small] at (270,5.7) {All parents};
\draw[live] (1010,5.7)--(1135,5.7);
\node[right,font=\small] at (1140,5.7) {Parents with a winning suffix};
\node[font=\small] at (1113,-1.03) {Frames already played};
\end{tikzpicture}
\caption{Layer widths before and after trimming the ABFFL graph.
Each point shows the maximum in ten consecutive layers, plotted at
the start of the block. The last block contains seven layers. The
vertical scale is logarithmic.}
\label{fig:width}
\end{figure}

\subsection{Thirteen words and six families}
The calculation of Section~\ref{sec:alg} gives
$1.55518\times10^{1265}$ successful input sequences to six significant
figures. Their proportion among all $5^{2227}$ sequences is about
$3.85\times10^{-292}$. Uniformly random inputs have little to do with
human execution. All these paths produce just 13 crossing words, with
a common prefix of 104 crossings. Counting undirected edge multiplicities
gives the six families in Table~\ref{tab:families}.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrr}
\toprule
Family & Words & Length & Key 1 & Key 2 & Reversals & Changes\\
\midrule
A\enspace Double Take &4&331&1,089&1,761&25&101\\
B\enspace Fever Dream &2&334&1,091&1,764&26&105\\
C\enspace Afterimage &2&334&1,091&1,764&26&105\\
D\enspace D\'ej\`a Vu &2&332&1,090&1,764&26&103\\
E\enspace Night Shift &1&333&1,089&1,761&25&101\\
F\enspace Catnap &2&333&1,089&1,761&25&101\\
\bottomrule
\end{tabular}
\caption{Length counts tile crossings. Key frames and heading reversals
after the opening describe the published replays. The last column gives
the minimum number of changes of input for each word in the family,
over the recorded graph.}
\label{tab:families}
\end{table}

Under Theorem~\ref{thm:transfer}'s assumptions, exhaustion at the
earlier deadline and any one replay here imply that the least time is
2,227 frames, or 36.7455 seconds. Replaying all 13 words verifies that each occurs in a winning execution of the model.

On the recorded graph the minimum number of changes is 101, attained by
seven words and
approximately $3.13076\times10^{91}$ input sequences. Each published
replay achieves the minimum for its word. Fever Dream I admits exactly
twice as many 105-change sequences as Fever Dream II. Thus even equal
directed edge counts and equal minima can hide a difference in the
number of ways to realize a route.

\newpage
The two Fever Dream words differ at crossings 213--220,
numbered from one. At $(21,6)$ the two orders are
\[
 \underbrace{\mathrm{LR}}_{\text{west}}\,
 \underbrace{\mathrm{DU}}_{\text{south}}\,
 \underbrace{\mathrm{RRLL}}_{\text{east}}
 \qquad\text{and}\qquad
 \underbrace{\mathrm{RRLL}}_{\text{east}}\,
 \underbrace{\mathrm{DU}}_{\text{south}}\,
 \underbrace{\mathrm{LR}}_{\text{west}} .
\]
The sampled player positions differ on frames 1,444--1,478 inclusive. Both
finish at $(24,25)$, as do C and D. Families A, E and F finish at
$(23,27)$. Every published 2,227-frame sequence collects its keys after 122 and
187 dots. Removing crossings 110 and 111 from either Fever Dream word
gives the corresponding D\'ej\`a Vu word. Reducing length by two here
saves two control changes and no frames.

A \repo{tools/booey_swaps.py}{detector} marks consecutive samples in
which the player and a ghost exchange adjacent tiles. It finds one such
exchange in each of the nine replays outside A, at frame 2,199 in B and
C, 2,186 in D and 891 in E and F. There are none in the four A replays.
These are candidate pass-throughs, sometimes called \emph{booeys}.
The samples alone do not identify the ghost's vulnerability or the
instant of collision testing. No exclusion relies on this detector.

\subsection{Comparisons and timing tolerance}
We reconstructed four published patterns \cite{patterns} from visible
positions and searched for successful timings on the same prelude.
Table~\ref{tab:public} measures the resulting input files. Footage
does not uniquely determine the player's inputs. The measurements
therefore do not establish original performance times or a world record.

\begin{table}[ht]
\centering
\begin{tabular}{llrrr}
\toprule
Pattern & Attribution & Frames & Seconds & Reversals\\
\midrule
Unpattern & Todd (qnz)&2,265&37.3725&18\\
F-4 & David Race&2,420&39.9300&9\\
Tornado & Don Hodges&2,519&41.5635&4\\
The Screamer & Chris Ayra (attributed)&2,601&42.9165&0\\
\bottomrule
\end{tabular}
\caption{Retimed reconstructions. Each wins both keys and clears
the board without dying. The opening choice is excluded from reversals.}
\label{tab:public}
\end{table}

Fever Dream saves 38 frames relative to the Unpattern reconstruction.
Changing the order of visits and redistributing short returns yielded
two 331-crossing variants of Unpattern at 2,229 frames. Further
improvement required looking beyond their fixed edge multiset under
the \repo{research/ordered.md}{ordering and timing tests}.

The Screamer illustrates another objective. In the reconstructed
sequence hold the initial choice fixed and perturb the absolute frame
of each of 79 subsequent changes independently by up to five frames.
All $11^{79}$ choices retain both prizes, the finish time and zero
reversals in the model. A single change moved from input 878 to 872
leads to death at frame 891, so the uniform integer radius is exactly
five. The \repo{database/README.md}{timing test} branches over each
nonoverlapping window and merges equal machine and monitor states
before the next. It models absolute errors without accumulated drift.

\section{Verification and reproducibility}
\label{sec:verification}
\paragraph{Recomputing the finite result.}
The pinned archive \cite{archive} includes a compressed graph, output
words, exact integer counts, input files and checksums. For the
smallest independent computation, use Python 3.10 or later at the
repository root and run
\begin{verbatim}
cd research/switches
python3 routes.py | diff -u results.txt -
python3 forward.py
\end{verbatim}
The first calculation finds the words by backward induction. The
second takes one word at a time and moves forward, keeping the vertex,
matched prefix length and previous input. Both agree on all 13 totals,
minima and counts of minimizers. They share the compressed graph.
The \repo{research/switches/README.md}{extraction instructions} explain
how to check the reduction against the full table. Every nonterminal
row is an array of triples giving input, output and successor.
Rows are local to a layer. Inputs are numbered from zero in the order
neutral, up, left, right, down. Output zero denotes silence, followed
by right, down, left, up.

\paragraph{From the program to the graph.}
Initial candidates came from retiming and beam search. A Python model
using Gurobi supplied the preliminary 291-edge result. The deadline
calculation uses integer routines in C++ and Python. A Rust
implementation of the processor, board and monitor drives the
breadth-first branch-and-bound search. The
\repo{research/trigger.md}{deadline report} specifies the earlier
partitions, limits and replay checks. To rerun the final group use
\texttt{tools/verify-ties} with the local archive path. The program
chips are required for emulation and are excluded from the distribution.

\paragraph{Replay evidence.}
The Rust and Rattle builds use the same machine core, with Rattle
compiling its Rust dialect in unproved mode. They agree on the 30
observed bytes per sample in all 63,121 samples from reset for each
published winner and each of the 13 newly extracted minimizing
sequences. These samples include the prelude and periods outside
active play. A separate execution using the MAME core through
RetroArch also matches all 30 bytes at every sample for each of the
two published Fever Dream sequences. The observations include ports,
positions and scoring state. Agreement leaves hidden state and other
branches untested.

All 13 published winners can be played by holding each requested
direction until the next change, without neutral. Neutral remains a
legal input. In a \repo{research/neutral.md}{control experiment}
on board 1 the player starts by moving left while the input requests
up. Releasing at input 9 cancels the pending turn. Releasing at input
10 allows it. Eliminating neutral in general would need a separate
argument.

\newpage
\paragraph{Scope of the Lean proofs.}
With Lean 4.36.0 and Python, run the following from the repository
root without program chips.
\begin{verbatim}
tools/verify-ninth
tools/verify-ties --check-only
tools/verify-ghost-final
\end{verbatim}
The \repo{research/optimality.md}{optimality formalization} checks the
two Fever Dream durations and recorded clear events, the conditional
slot bounds and all 17,568 layer balance equations. A balance equation
can remain true if a single death is misclassified as a merge.
The conditional theorem \texttt{Ninth.bothBest} takes semantic coverage
and trace correspondence as hypotheses.

The \repo{research/ties.md}{enumeration formalization} proves the
suffix-set recursion and checks the 13 words and six multisets by kernel
reduction on a compact 1,105-row graph. It also checks recorded replay
events. An executable Lean calculation reads the full binary table.
Its execution, the compression into 1,105 rows, the action-preserving
extraction and the minimum-change computation are outside the kernel
check.

For the \repo{research/ghost-final.md}{last exclusion}, 72 distinct
representatives contain 24 distinct machine snapshots and four distinct
graph nodes. Lean checks the three status bytes $(1,3,3)$ on all 360
recorded successors. An unaccelerated native test also finds death for
all $72\cdot5\cdot4\cdot37=53,280$ combinations of representative,
input, idle phase and clock offset. Lean verifies a 37-T-state loop
for four instructions under memory and register hypotheses. The
connection from each snapshot through the interrupt and game program
to its successor remains open.

\section{Conclusion}
Keeping the action labels makes it possible to ask how much control a
route requires after the search has finished. Discarding them still
permits a much smaller certificate for the set of routes. On this
instance these two representations separate 13 crossing orders into
six edge families and three different minima for control changes.
The next step toward unconditional optimality is to justify the filters
on every relevant execution. A particularly useful test would be to
derive a first-exit cost bound from program instructions that also
accounts for the exceptional three-pixel updates. A proof restricted
to the winning examples would leave the excluded branches unresolved.

\paragraph{Methodology and acknowledgments.}
Christopher D. Long proposed the research problem, specified the play
objectives, suggested working backward from the keys and excluding
branches by their remaining time and ghost behavior, and directed
the comparisons. OpenAI Codex with GPT-6 family models assisted in
algorithm design, programming, running experiments, mathematical
arguments, partial Lean formalization and literature searches, and
generated most of the manuscript text. The public demonstrations
and explanations by the players cited below made the comparison
possible. Correspondence and reproducibility reports are welcome
through the \href{https://github.com/long-algorithms/pacman-patterns/issues}{project issue tracker}.

\paragraph{License.}
This article is available under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International}.

\end{document}